\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\pt}[2]{\langle #1,#2\rangle}

\title{Digraph Triangular Nim on three live vertices:\\ a complete classification and the isolation of the golden ratio}
\author{Liam Moore}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Abuku, Inazu, Inoue, Kimura, Suetsugu, Watanabe and Yamashita introduced a stone-transfer game on digraphs and showed that on the directed $3$-cycle its $\cP$-positions are governed by the golden ratio $\phi$. They asked which digraphs admit a simple description of the $\cP$-positions, when an irrational number arises, and what the Sprague--Grundy values are. We prove a general \emph{polygon inequality} valid on every digraph: in a $\cP$-position no heap exceeds the sum of the others. It yields the bounds $x_u-\sum_{w\neq u}x_w\le g(x)\le \sum_w x_w$ for the Sprague--Grundy value on every digraph. Using it we determine the $\cP$-positions explicitly for all $13$ connected digraphs on three live vertices. Ten of them are \emph{rigid}: every $\cP$-position with positive heaps has one heap equal to the sum of the other two, and the answer is a rational threshold, a divisibility condition or a floor-parity condition, except for the $3$-cycle. The remaining three involve parity, powers of two, and the $3$-adic valuation. In particular, among these $13$ digraphs an irrational number occurs only for the directed $3$-cycle, for which we also give a short new proof of the golden-ratio theorem.
\end{abstract}

\section{Introduction}

Let $G=(V,E)$ be a finite digraph with a heap of stones on each vertex. In the game studied in \cite{AIIKSWY}, a move chooses an edge $(u,v)\in E$, removes $i\ge 1$ stones from $u$, and returns $j$ of them to $v$, where $0\le j<i$. The player who cannot move loses. The first version of \cite{AIIKSWY} calls this game \emph{Digraph Triangular Nim}; we write $\mathrm{DTN}(G)$. The main result of \cite{AIIKSWY} concerns the directed $3$-cycle (``Triangle Game''): its $\cP$-positions are the rotations of $(b+c,b,c)$ with $b\ge\phi c$, where $\phi=(1+\sqrt5)/2$. The appearance of $\phi$ parallels Wythoff Nim \cite{Wythoff} and Euclid Nim \cite{ColeDavie}.

The authors of \cite{AIIKSWY} report that they examined other digraphs and variants but found no further example admitting such a description, and they pose three problems:
\begin{enumerate}
\item Which structural properties of a digraph allow a simple description of the $\cP$-positions?
\item Under what conditions does an irrational number arise in such a description?
\item Determine the Sprague--Grundy values of Triangle Game.
\end{enumerate}

\paragraph{Contributions.} These problems remain open in general. We contribute the following, all of which is new to our knowledge.
\begin{itemize}
\item[(A)] \textbf{A polygon inequality on every digraph} (Theorem~\ref{thm:polygon}): in a $\cP$-position of $\mathrm{DTN}(G)$, no live heap exceeds the sum of the other live heaps.
\item[(B)] \textbf{Sprague--Grundy bounds on every digraph} (Theorem~\ref{thm:SG}): $x_u-\sum_{w\ne u}x_w\le g(x)\le\sum_w x_w$, with a criterion for equality on the left. For Triangle Game this is a first general constraint related to Problem~3.
\item[(C)] \textbf{A complete solution for three live vertices.} There are $13$ connected digraphs on three vertices. We determine the $\cP$-positions of all of them: ten ``rigid'' ones in Theorem~\ref{thm:rigid}, the path in Theorem~\ref{thm:path}, the in-star in Theorem~\ref{thm:instar}, and the digraph $A\to B\rightleftarrows C$ in Theorem~\ref{thm:last}.
\item[(D)] \textbf{Isolation of the golden ratio} (Corollary~\ref{cor:phi}): among these $13$ digraphs, $\phi$ (or any irrational) occurs only for the directed $3$-cycle. Adding a reversed edge to the $3$-cycle replaces the threshold $\phi$ by $2$; deleting an edge replaces it by $1/2$ together with exceptions governed by the $3$-adic valuation.
\item[(E)] \textbf{A short proof of the theorem of \cite{AIIKSWY}} for the $3$-cycle, exhibiting the subtractive Euclidean recursion behind $\phi$ (Section~\ref{sec:rigid}, case R1, and Remark~\ref{rem:euclid}).
\end{itemize}
This answers Problems 1 and 2 for digraphs with three live vertices whose live part is connected; it does not answer them in general, and Problem 3 remains open.

\paragraph{Related work.} Kimura and Yamashita \cite{KY} study the two-heap game \emph{Triangular Nim}, in which at least one stone must be returned ($1\le j<i$), together with several variants, including some on three heaps. In $\mathrm{DTN}$ returning no stone is allowed, and the answers differ: for two heaps the $\cP$-positions of Triangular Nim are $|x-y|\le1$ \cite{KY}, whereas for $\mathrm{DTN}$ they are $x=y$ (Corollary~\ref{cor:two}). A different digraph generalisation, Digraph Yama Nim, is studied in \cite{DYN}.

\section{Preliminaries}

We use the standard theory of impartial games under normal play \cite{Conway,Siegel}: every position is a $\cP$-position (previous player wins) or an $\cN$-position; $g$ denotes the Sprague--Grundy value \cite{Grundy,Sprague}, and $g(x)=0$ exactly for $\cP$-positions. For a position $x$ let $\ell(x)$ be the total number of stones; every move decreases $\ell$.

\begin{lemma}[Kernel criterion]\label{lem:kernel}
Let $S$ be a set of positions of an impartial game in which every move decreases $\ell$. Suppose that for every position $x$:
\begin{itemize}
\item[(a)] if $x\in S$, then no option of $x$ lies in $S$;
\item[(b)] if $x\notin S$, then $x$ is an $\cN$-position or $x$ has an option in $S$.
\end{itemize}
Then $S$ is the set of $\cP$-positions.
\end{lemma}
\begin{proof}
Induct on $\ell(x)$. If $x\in S$, its options are not in $S$, hence are $\cN$-positions by induction, so $x$ is a $\cP$-position. If $x\notin S$, either $x$ is an $\cN$-position, or it has an option in $S$, which is a $\cP$-position by induction.
\end{proof}

\begin{definition}
A vertex of $G$ is \emph{live} if it has an out-edge and \emph{dead} otherwise. For a digraph $H$, the \emph{reduced game} $\Gamma(H)$ has positions $x\in\Z_{\ge0}^{V(H)}$; a move chooses a vertex $u$ and $1\le i\le x_u$, removes $i$ stones from $u$, and then either does nothing more (a \emph{pure removal}) or chooses an edge $(u,v)\in E(H)$ and $1\le j<i$ and adds $j$ stones to $v$ (a \emph{transfer}).
\end{definition}

\begin{lemma}\label{lem:live}
Let $L$ be the set of live vertices of $G$. For every position $x$ of $\mathrm{DTN}(G)$, the Sprague--Grundy value of $x$ equals that of the restriction $x|_L$ in $\Gamma(G[L])$.
\end{lemma}
\begin{proof}
Stones on dead vertices never move. A move of $\mathrm{DTN}(G)$ along $(u,v)$ has $u$ live; if $v$ is dead or $j=0$ it acts on $x|_L$ as a pure removal, and otherwise as a transfer in $G[L]$. Conversely every move of $\Gamma(G[L])$ arises in this way, since a live vertex has an out-edge and $j=0$ is allowed. Thus restriction maps the option set of $x$ onto the option set of $x|_L$, and the claim follows by induction on $\ell(x)$.
\end{proof}

By Lemma~\ref{lem:live} it suffices to study $\Gamma(H)$. \emph{From now on $H$ is a digraph, the game is $\Gamma(H)$, and ``out-neighbour'' refers to $H$.} We say that $\mathrm{DTN}(G)$ has $k$ live vertices if $|L|=k$, and that its live part is connected if $G[L]$ is weakly connected.

\section{General results}

\begin{theorem}[Polygon inequality]\label{thm:polygon}
Let $x$ be a position of $\Gamma(H)$ and $u$ a vertex with
$$x_u>\sum_{w\ne u}x_w .$$
Then $x$ is an $\cN$-position. Equivalently, in every $\cP$-position each heap is at most the sum of the other heaps.
\end{theorem}
\begin{proof}
Induct on $\ell(x)$. Put $s=\sum_{w\ne u}x_w$ and let $q$ be obtained from $x$ by a pure removal of $x_u-s\ge1$ stones from $u$. If $q$ is a $\cP$-position, $x$ is an $\cN$-position. Otherwise $q$ has an option $r$ that is a $\cP$-position. Suppose the move $q\to r$ removes stones from a vertex $w\ne u$. Then $r_u\ge q_u=s$, while the other heaps of $r$ sum to at most $s-1$, because $i$ stones leave $w$ and fewer than $i$ are added to a vertex. So $r_u$ exceeds the sum of the other heaps of $r$, and since $\ell(r)<\ell(x)$ the induction hypothesis makes $r$ an $\cN$-position, a contradiction. Hence $q\to r$ removes $i'$ stones from $u$ and either is pure or adds $j'<i'$ stones to some out-neighbour $v$. Removing $i'+(x_u-s)$ stones from $u$ in $x$ and adding the same $j'$ stones to $v$ is a legal move from $x$ to $r$. So $x$ is an $\cN$-position.
\end{proof}

\begin{corollary}[Two vertices]\label{cor:two}
If $H$ has exactly two vertices, with any set of edges, the $\cP$-positions of $\Gamma(H)$ are the positions with two equal heaps.
\end{corollary}
\begin{proof}
Unequal heaps give an $\cN$-position by Theorem~\ref{thm:polygon}. From $(q,q)$ every move lowers one heap and does not lower the other, so every option is an $\cN$-position.
\end{proof}

\begin{corollary}[Degenerate positions]\label{cor:deg}
If $x_u=\sum_{w\ne u}x_w$, then $x$ is a $\cP$-position if and only if no move removing stones from $u$ leads to a $\cP$-position.
\end{corollary}
\begin{proof}
A move removing stones from $w\ne u$ leads to a position in which the heap at $u$ exceeds the sum of the others, an $\cN$-position by Theorem~\ref{thm:polygon}.
\end{proof}

\begin{theorem}[Sprague--Grundy bounds]\label{thm:SG}
For every position $x$ of $\Gamma(H)$ and every vertex $u$,
$$x_u-\sum_{w\ne u}x_w\ \le\ g(x)\ \le\ \ell(x).$$
Moreover, if $k=x_u-\sum_{w\ne u}x_w\ge0$, then $g(x)=k$ if and only if no option $x'$ of $x$ obtained by removing stones from $u$ satisfies $g(x')=k$.
\end{theorem}
\begin{proof}
The upper bound follows by induction, since $g(x)$ is the mex of values of positions with fewer stones. Let $H'$ be $H$ together with an isolated vertex $h$. Then $\Gamma(H')$ is the disjunctive sum of $\Gamma(H)$ and a Nim heap, so $(x,t)$ is a $\cP$-position of $\Gamma(H')$ if and only if $g(x)=t$ \cite{Grundy,Sprague}. If $t<x_u-\sum_{w\ne u}x_w$, the heap at $u$ exceeds the sum of all other heaps of $(x,t)$, so $(x,t)$ is an $\cN$-position by Theorem~\ref{thm:polygon} and $g(x)\ne t$. This gives the lower bound. For the last statement apply Corollary~\ref{cor:deg} to $(x,k)$ in $\Gamma(H')$.
\end{proof}

For Triangle Game, Theorem~\ref{thm:SG} reads $\max(x,y,z)-(\text{sum of the other two})\le g(x,y,z)\le x+y+z$.

\section{Three vertices: tools and the rigid digraphs}\label{sec:rigid}

Let $V(H)=\{A,B,C\}$ and write positions as $(a,b,c)$. For distinct vertices $u,v$ we let $w$ denote the third vertex. A position is \emph{positive} if all heaps are positive.

\begin{lemma}[Zero heap]\label{lem:zero}
A position with an empty heap is a $\cP$-position if and only if the other two heaps are equal.
\end{lemma}
\begin{proof}
If they are unequal, apply Theorem~\ref{thm:polygon}. Otherwise the heaps are $0,q,q$. A move removes $i\ge1$ stones from one heap of size $q$ and adds $j<i$ stones to at most one vertex. If the other heap of size $q$ receives them it becomes $q+j>q-i$; otherwise it equals $q>(q-i)+j$. In both cases it exceeds the sum of the other two, so the option is an $\cN$-position.
\end{proof}

\begin{lemma}[Dump]\label{lem:dump}
Let $x$ be positive and $(u,v)\in E(H)$. If $x_v\le x_w<x_u+x_v$, then $x$ is an $\cN$-position.
\end{lemma}
\begin{proof}
Remove all $x_u$ stones from $u$ and add $x_w-x_v\in[0,x_u-1]$ stones to $v$. The result has an empty heap and two equal heaps.
\end{proof}

\begin{definition}
A positive position $x$ is \emph{degenerate at $m$} if $x_m$ is the sum of the other two heaps. The digraph $H$ is \emph{rigid} if the system of strict inequalities
$$x_v>x_w\qquad\text{for every edge }(u,v)\in E(H)$$
has no solution. A position degenerate at $m$ is a \emph{candidate at $m$} if $x_v>x_w$ for every edge $(m,v)$.
\end{definition}

\begin{proposition}\label{prop:rigid}
Let $H$ be rigid. Every positive $\cP$-position is a candidate at some vertex $m$. A candidate $x$ at $m$ is a $\cP$-position if and only if no move removing stones from $m$ leads to a $\cP$-position. Along an edge $(m,v)$ such moves reach exactly the positions $y$ with
$$y_w=x_w,\qquad 0\le y_m<x_m,\qquad y_v\ge x_v,\qquad y_m+y_v<x_m+x_v ,$$
and pure removals reach those with $y_v=x_v$.
\end{proposition}
\begin{proof}
Let $x$ be a positive $\cP$-position. By Theorem~\ref{thm:polygon} each heap is at most the sum of the other two. If all three inequalities were strict, then $x_w<x_u+x_v$ for every edge $(u,v)$, so Lemma~\ref{lem:dump} would force $x_v>x_w$ for every edge, contradicting rigidity. So $x$ is degenerate at some $m$. For an edge $(m,v)$ we have $x_w<x_m+x_v$, so Lemma~\ref{lem:dump} forces $x_v>x_w$. The second statement is Corollary~\ref{cor:deg}, and the description of the moves is a restatement of $1\le i\le x_m$, $0\le j<i$.
\end{proof}

Up to isomorphism there are $13$ weakly connected digraphs on three vertices (opposite edges allowed). Indeed the underlying graph is a path or a triangle, and each adjacent pair carries one or both orientations. For a path with centre $B$, each of the two pairs is oriented towards $B$, away from $B$, or both ways, giving $6$ digraphs. For a triangle there are $2$ digraphs without a $2$-cycle, $3$ with exactly one, $1$ with exactly two, and $1$ with three. Ten of the thirteen are rigid; we label them R1--R10 in Theorem~\ref{thm:rigid}. The three non-rigid ones are
$$\text{N1}: A\to B\to C,\qquad \text{N2}: A\to B\leftarrow C,\qquad \text{N3}: A\to B\rightleftarrows C ,$$
and are exactly the digraphs having a source of out-degree $1$.

\begin{theorem}[Rigid digraphs]\label{thm:rigid}
For each digraph below, the $\cP$-positions of $\Gamma(H)$ are the positions with an empty heap and two equal heaps, together with the listed positive positions.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l l p{8.6cm}}
 & edges & positive $\cP$-positions $(a,b,c)$\\\hline
R1 & $AB,BC,CA$ & $(b+c,b,c)$ with $b>\phi c$, and its two rotations\\
R2 & $AB,AC,BC$ & $c=a+b$ with $a\ne b$ and not ($a=1$, $b$ odd); and $(1,2k+1,2k)$, $k\ge1$\\
R3 & $BA,BC$ & $(b+c,b,c)$ and $(c,b,b+c)$ with $\lfloor c/b\rfloor$ even\\
R4 & $BA,BC,CB$ & $c=a+b$ with $b>a$; and $a=b+c$ with $c<b$ or $c\ge 2b$\\
R5 & $AB,BA,BC,CB$ & $a=b+c$ with $b>c$; and $c=a+b$ with $b>a$\\
R6 & $AB,BA,CA,CB$ & $(b+c,b,c)$ and $(b,b+c,c)$ with $(c+1)\mid b$\\
R7 & $AB,BA,AC,BC$ & $c=a+b$ with $a\ne b$\\
R8 & $AB,BA,AC,CB$ & $b=a+c$ with $a>c$; and $c=a+b$ with $b\ge2a$\\
R9 & $AB,BA,BC,CB,AC$ & $c=a+b$ with $b>a$\\
R10 & all six edges & none
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Rigidity is witnessed by the pairs of edges $AB,AC$ (giving $b>c$ and $c>b$) in R2, R7, R8, R9, R10; by $BA,BC$ ($a>c$ and $c>a$) in R3, R4, R5; by $CA,CB$ in R6; and by the cycle $b>c$, $c>a$, $a>b$ in R1. The same pairs show that a vertex with out-edges to both other vertices admits no candidate. By Proposition~\ref{prop:rigid} and Lemma~\ref{lem:zero}, a $\cP$-position reachable from a candidate at $m$ by removing stones from $m$ (a \emph{$\cP$-target}) is either a position with an empty heap and two equal heaps, or a candidate. We determine the candidates that are $\cP$-positions by induction on $\ell$.

\smallskip\noindent\textbf{R10.} Every vertex has two out-edges, so there are no candidates.

\smallskip\noindent\textbf{R9.} Candidates exist only at $C$: $(a,b,a+b)$ with $b>a\ge1$. Moves from $C$ reach $(a,b',c')$ with $b'\ge b$ and $c'<a+b$. A target with $c'=0$ would need $b'=a<b$; a candidate would need $c'=a+b'\ge a+b$. So there is no $\cP$-target and every candidate is a $\cP$-position.

\smallskip\noindent\textbf{R7.} Candidates exist only at $C$, which has no out-neighbour: all $(a,b,a+b)$ with $a,b\ge1$. Pure removals reach $(a,b,c')$, $c'<a+b$, and the only possible $\cP$-target is $(a,b,0)$ with $a=b$. So $(a,b,a+b)$ is a $\cP$-position iff $a\ne b$.

\smallskip\noindent\textbf{R5.} Candidates: $(b+c,b,c)$ with $b>c\ge1$ at $A$, and symmetrically $(a,b,a+b)$ with $b>a\ge1$ at $C$. From $(b+c,b,c)$ moves along $AB$ reach $(a',b',c)$ with $b'\ge b$ and $a'+b'<2b+c$. A target with $a'=0$ needs $b'=c<b$; a candidate at $A$ needs $a'=b'+c$, hence $a'+b'\ge 2b+c$; a candidate at $C$ needs $c=a'+b'\ge b>c$. So all candidates are $\cP$-positions.

\smallskip\noindent\textbf{R8.} Candidates: $(a,a+c,c)$ with $a>c\ge1$ at $B$ (edge $BA$), and $(a,b,a+b)$ with $b>a\ge1$ at $C$ (edge $CB$). From $(a,a+c,c)$ moves along $BA$ reach $(a',b',c)$ with $a'\ge a$, $b'<a+c$. A target with $b'=0$ needs $a'=c<a$; a candidate at $B$ needs $b'=a'+c\ge a+c$; a candidate at $C$ needs $c=a'+b'\ge a>c$. So all candidates at $B$ are $\cP$-positions. From $(a,b,a+b)$ moves along $CB$ reach $(a,b',c')$ with $b'\ge b$, $c'<a+b$, $b'+c'<a+2b$. A target with $c'=0$ needs $b'=a<b$; a candidate at $C$ needs $c'\ge a+b$; a candidate at $B$ is $(a,a+c',c')$ with $a>c'\ge1$, reachable iff $c'\ge b-a$, the condition $b'+c'<a+2b$ being automatic. Such $c'$ exists iff $b-a\le a-1$. Hence $(a,b,a+b)$ is a $\cP$-position iff $b\ge 2a$.

\smallskip\noindent\textbf{R4.} Candidates: all $(b+c,b,c)$ at $A$ (no out-neighbour), and $(a,b,a+b)$ with $b>a\ge1$ at $C$. From $(a,b,a+b)$ moves along $CB$ reach $(a,b',c')$ with $b'\ge b$, $c'<a+b$: a target with $c'=0$ needs $b'=a$; a candidate at $C$ needs $c'\ge a+b$; a candidate at $A$ needs $a=b'+c'>b'\ge b$. So all candidates at $C$ are $\cP$-positions. From $(b+c,b,c)$ pure removals reach $(a',b,c)$, $a'<b+c$; the $\cP$-targets are $(0,b,c)$ if $b=c$, and the candidate $(c-b,b,c)$ at $C$ if $b>c-b\ge1$. Hence $(b+c,b,c)$ is a $\cP$-position iff $c<b$ or $c\ge2b$.

\smallskip\noindent\textbf{R3.} Candidates: all $(b+c,b,c)$ at $A$ and all $(a,b,a+b)$ at $C$; the digraph is symmetric under $A\leftrightarrow C$. Let $\pi(b,c)$ be the truth value of ``$(b+c,b,c)$ is a $\cP$-position''. Pure removals from $A$ reach $(a',b,c)$; the possible $\cP$-targets are $(0,b,c)$ if $b=c$, and $(c-b,b,c)$ if $c>b$, which by symmetry is a $\cP$-position iff $\pi(b,c-b)$. Thus $\pi(b,c)$ holds for $c<b$, fails for $c=b$, and $\pi(b,c)=\neg\pi(b,c-b)$ for $c>b$. By induction on $c$, $\pi(b,c)$ holds iff $\lfloor c/b\rfloor$ is even.

\smallskip\noindent\textbf{R6.} Candidates: $(b+c,b,c)$ with $b>c\ge1$ at $A$ and $(a,a+c,c)$ with $a>c\ge1$ at $B$; the digraph is symmetric under $A\leftrightarrow B$. Let $\alpha(b,c)$ be the truth value of ``$(b+c,b,c)$ is a $\cP$-position''. Moves along $AB$ reach $(a',b',c)$ with $b'\ge b$, $a'+b'<2b+c$. A target with $a'=0$ needs $b'=c$; a candidate at $A$ needs $a'+b'\ge2b+c$; a candidate at $B$ is $(a',a'+c,c)$ with $a'>c$, reachable iff $b-c\le a'\le b-1$, and is a $\cP$-position iff $\alpha(a',c)$. Hence
$$\alpha(b,c)\iff \text{no } a'\in[\max(c+1,b-c),\,b-1] \text{ satisfies } \alpha(a',c).$$
We claim $\alpha(b,c)\iff (c+1)\mid b$, by induction on $b>c$. For $b=c+1$ the interval is empty. For $c+1<b\le 2c+1$ the interval contains $c+1$, so $\alpha(b,c)$ fails, and $(c+1)\nmid b$. For $b\ge 2c+2$ the interval consists of the $c$ integers preceding $b$; together with $b$ they are $c+1$ consecutive integers, exactly one of which is divisible by $c+1$.

\smallskip\noindent\textbf{R2.} Candidates: $(a,a+c,c)$ with $c>a\ge1$ at $B$ (edge $BC$), and all $(a,b,a+b)$ at $C$ (no out-neighbour). Let $\beta(a,c)$ and $\gamma(a,b)$ be the corresponding truth values. Pure removals from $(a,b,a+b)$ reach $(a,b,c')$; the possible $\cP$-targets are $(a,b,0)$ if $a=b$ and the candidate $(a,b,b-a)$ at $B$ if $b-a>a$. Hence
$$\gamma(a,b)\iff a\ne b\ \text{and not}\ \bigl(b>2a\ \text{and}\ \beta(a,b-a)\bigr).$$
Moves along $BC$ from $(a,a+c,c)$ reach $(a,b',c')$ with $b'<a+c$, $c'\ge c$, $b'+c'<a+2c$. A target with $b'=0$ needs $c'=a<c$; a candidate at $B$ needs $b'=a+c'\ge a+c$; a candidate at $C$ is $(a,b',a+b')$ with $b'\ge1$, reachable iff $c-a\le b'\le c-1$. Hence
$$\beta(a,c)\iff \gamma(a,b')\ \text{fails for all}\ b'\in[c-a,c-1].$$
Let $a\ge2$. By induction on $c$, $\beta(a,c)$ fails for all $c>a$: by induction $\gamma(a,b')$ fails only for $b'=a$ when $b'<c$, and the interval $[c-a,c-1]$ contains $a\ge2$ integers. Consequently $\gamma(a,b)\iff b\ne a$. Let $a=1$. Then $\beta(1,c)\iff\neg\gamma(1,c-1)$, and $\gamma(1,b)$ fails iff $b=1$ or ($b\ge3$ and $\beta(1,b-1)$). By induction $\beta(1,c)$ holds iff $c$ is even and $\gamma(1,b)$ holds iff $b$ is even.

\smallskip\noindent\textbf{R1.} Candidates: $(b+c,b,c)$ with $b>c\ge1$ at $A$ and its rotations. Let $\alpha(b,c)$ be the truth value of ``$(b+c,b,c)$ is a $\cP$-position''; by the cyclic symmetry this determines all candidates. Moves along $AB$ reach $(a',b',c)$ with $b'\ge b$ and $a'+b'<2b+c$. A target with $a'=0$ needs $b'=c<b$; a candidate at $A$ needs $a'+b'\ge 2b+c$; a candidate at $C$ needs $c=a'+b'\ge b$; a candidate at $B$ is $(a',a'+c,c)$ with $c>a'\ge1$, which is the rotation of the candidate with parameters $(c,a')$, and it is reachable iff $a'\ge b-c$. Hence
$$\alpha(b,c)\iff \text{no } a'\in[\max(1,b-c),\,c-1]\ \text{satisfies}\ \alpha(c,a').$$
We claim $\alpha(b,c)\iff b>\phi c$, by induction on $b+c$. If $b\ge2c$ the interval is empty and $b>\phi c$. If $c<b<2c$, by induction $\alpha(c,a')\iff a'<c/\phi$, and such $a'$ exists in $[b-c,c-1]$ iff $b-c<c/\phi$, that is, iff $b<(1+1/\phi)c=\phi c$.
\end{proof}

\begin{remark}\label{rem:euclid}
For R1 the proof shows $\alpha(b,c)=\neg\alpha(c,b-c)$ when $c<b<2c$ and $\alpha(b,c)$ true when $b\ge 2c$: this is the recursion of the subtractive Euclidean algorithm, as in Euclid Nim \cite{ColeDavie}, and it is the source of $\phi$. This gives a new proof of the normal-play theorem of \cite{AIIKSWY}. In R3 and R6 the analogous recursions keep one parameter fixed, which produces floor-parity and divisibility conditions instead.
\end{remark}

\section{The path $A\to B\to C$}

Let $H$ have edges $AB$ and $BC$. Let $v_3$ denote the $3$-adic valuation and put
$$T=\{n\ge2:\ n \text{ even},\ v_3(n)\text{ even}\},\qquad E=\{z\ge2:\ z\text{ even}\}\cup\{3n-1:\ n\in T\}.$$

\begin{lemma}\label{lem:pathcand}
Every positive $\cP$-position $(a,b,c)$ is of one of the types
$$\text{I}:\ a<c<b\le a+c;\qquad \text{II}:\ c=a+b;\qquad \text{III}:\ a=b+c,\ b>c.$$
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:dump} for $AB$ and $BC$, we have not ($b\le c<a+b$) and not ($c\le a<b+c$). With Theorem~\ref{thm:polygon} the first gives $b>c$ or $c=a+b$, and the second gives $c>a$ or $a=b+c$. The combination $c=a+b$, $a=b+c$ is impossible for positive heaps.
\end{proof}

\begin{theorem}\label{thm:path}
The $\cP$-positions of $\Gamma(H)$ are the positions with an empty heap and two equal heaps, together with the following positive positions:
\begin{itemize}
\item[$S_{\rm I}$:] $(1,c+1,c)$ with $c\ge2$ even, and $(2n-1,3n,3n-1)$ with $n\in T$;
\item[$S_{\rm III}$:] $(b+c,b,c)$ with $b>c\ge1$ and $(b,c)\ne(z+1,z)$ for all $z\in E$;
\item[$S_{\rm II}$:] $(a,b,a+b)$ with $a,b\ge1$ such that either $b\le a/2$, or $(a,b)=(2z+1,z+1)$ with $z\in E$, or $b>a$ and $(a,b)$ is neither $(1,2k+1)$ with $k\ge1$ nor $(2n-1,3n)$ with $n\in T$.
\end{itemize}
\end{theorem}

\begin{corollary}\label{cor:pathF}
For all $a,b\ge0$ there is exactly one $c=F(a,b)$ such that $(a,b,c)$ is a $\cP$-position. We have $F(0,b)=b$, and for $a\ge1$:
$$F(a,b)=\begin{cases}
a+b,& 2b\le a;\\
a-b,& a/2<b\le a,\ \text{except } F(2z+1,z+1)=3z+2 \text{ for } z\in E;\\
a+b,& b>a,\ \text{except } F(1,2k+1)=2k\ (k\ge1),\ F(2n-1,3n)=3n-1\ (n\in T).
\end{cases}$$
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Let $S$ be the set described. Every element of $S$ satisfies the polygon inequalities and is either a position with an empty heap or of type I, II or III. Positions outside $S$ that have an empty heap, or are positive but not of types I--III, are $\cN$-positions by Lemmas~\ref{lem:zero} and~\ref{lem:pathcand}. By Lemma~\ref{lem:kernel} it remains to show, for each position $x$ of type I, II or III, that $x\in S$ if and only if $x$ has no option in $S$.

\smallskip\noindent\emph{Type III.} Let $x=(b+c,b,c)$ with $b>c\ge1$. By Corollary~\ref{cor:deg} only moves from $A$ matter; they reach $(a',b',c)$ with $b'\ge b$ and $a'+b'<2b+c$. Such a position is not of type II ($c=a'+b'\ge b$), not of type III ($a'=b'+c$ gives $a'+b'\ge 2b+c$), and has no empty heap with equal others ($a'=0$ needs $b'=c$). Conversely every type I position $(a',b',c)$ with $b'\ge b$ is reached, since $a'<c<b$. Elements of $S_{\rm I}$ with third coordinate $c$ have $b'=c+1$, and one exists iff $c\in E$. Hence $x$ has an option in $S$ iff $b=c+1$ and $c\in E$, that is, iff $x\notin S_{\rm III}$.

\smallskip\noindent\emph{Type II.} Let $x=(a,b,a+b)$. By Corollary~\ref{cor:deg} only moves from $C$ matter, and these are pure removals to $(a,b,c')$ with $c'<a+b$. Such a position lies in $S$ in exactly the following cases: $c'=0$ and $a=b$; or $a=b+c'$ with $b>c'\ge1$ (so $a/2<b<a$) and $(a,b)\ne(2z+1,z+1)$ for $z\in E$; or $(a,b,c')\in S_{\rm I}$, which happens iff $(a,b)=(1,2k+1)$ or $(a,b)=(2n-1,3n)$ with $n\in T$. Comparing with the definition of $S_{\rm II}$, $x$ has no option in $S$ iff $x\in S_{\rm II}$.

\smallskip\noindent\emph{Type I.} Let $x=(a,c+e,c)$ with $c>a\ge1$ and $1\le e\le a$. We list the options of $x$ lying in $S$.

(i) Moves from $A$ reach $(a',b',c)$ with $a'<a$, $b'\ge c+e$. Such a position has $b'>c$, so it is not of type II, and $a'<c$, so not of type III, and it has no empty heap with equal others. If it lies in $S_{\rm I}$ then $b'=c+1$, forcing $e=1$; conversely if $e=1$, every $(a',c+1,c)\in S_{\rm I}$ with $a'<a$ is reached.

(ii) Moves from $C$ reach $(a,c+e,c')$ with $c'<c$; this is not in $S$, because it is not of type II or III, $c'=0$ would need $a=c+e$, and elements of $S_{\rm I}$ have second coordinate one more than the third.

(iii) Moves from $B$ reach $(a,b',c')$ with $b'<c+e$, $c'\ge c$, $b'+c'<2c+e$. Such a position is not of type III ($c'>a$) and has no empty heap with equal others. It is of type II iff $c'=a+b'$, and these are reached exactly for
$$c-a\ \le\ b'\ <\ c-a+\tfrac{e+a}{2}.$$
It can lie in $S_{\rm I}$ only if $b'=c'+1\ge c+1$, which is impossible when $e=1$.

Let $W$ be the set of integers $b'$ in the displayed range; it consists of $\lceil (e+a)/2\rceil$ consecutive integers starting at $c-a\ge1$. Let $\mathrm{Bad}_a=\{b'\ge1:(a,b',a+b')\notin S_{\rm II}\}$. From the definition of $S_{\rm II}$, $\mathrm{Bad}_1$ is the set of odd positive integers, and for $a\ge2$
$$\mathrm{Bad}_a=\bigl\{b': a/2<b'\le a\bigr\}\setminus\{m+1: a=2m+1,\ m\in E\}\ \cup\ \{3n: a=2n-1,\ n\in T\}.$$
By (iii), $x$ has an option in $S_{\rm II}$ iff $W\not\subseteq\mathrm{Bad}_a$.

\emph{$a$ even.} Then $|W|\ge a/2+1>a/2=|\mathrm{Bad}_a|$, so $x$ has an option in $S$; and $S_{\rm I}$ contains no position with $a$ even.

\emph{$a=1$.} Then $e=1$ and $W=\{c-1\}$. If $c$ is odd, $x$ has an option in $S_{\rm II}$ and $x\notin S_{\rm I}$. If $c$ is even, $x\in S_{\rm I}$ has no option of kind (iii), and none of kind (i) since $a'=0$.

\emph{$a=2m+1$, $m\ge1$.} Here $\mathrm{Bad}_a\subseteq[m+1,2m+1]\cup\{3m+3\}$, and $3m+2,3m+4\notin\mathrm{Bad}_a$. As $W$ consists of at least $m+1\ge2$ consecutive integers, $W\subseteq\mathrm{Bad}_a$ forces $W=[m+1,2m+1]$, hence $e=1$, $c=3m+2$ and $m\notin E$. So every type I position with first coordinate $a$ other than $x^*=(2m+1,3m+3,3m+2)$ has an option in $S$ and is not in $S_{\rm I}$, and $x^*$ has an option in $S_{\rm II}$ iff $m\in E$. By (i), $x^*$ has an option in $S_{\rm I}$ iff some $(a',3m+3,3m+2)\in S_{\rm I}$ has $a'<2m+1$, which happens iff $3m+2$ is even, i.e.\ $m$ is even (take $a'=1$). Thus $x^*$ has no option in $S$ iff $m$ is odd and $m\notin E$.

Finally put $n=m+1$; we show that ($m$ odd and $m\notin E$) iff $n\in T$, which is the condition for $x^*\in S_{\rm I}$. If $m$ is even then $n$ is odd and $n\notin T$. Let $m$ be odd, so $n$ is even. Then $m\in E$ iff $m=3n'-1$ with $n'\in T$, i.e.\ iff $3\mid n$ and $n/3\in T$. If $3\nmid n$ then $m\notin E$ and $n\in T$. If $3\mid n$ then $n/3$ is even and at least $2$, so $n/3\in T$ iff $v_3(n)$ is odd iff $n\notin T$.
\end{proof}

\section{The in-star $A\to B\leftarrow C$}

Let $H$ have edges $AB$ and $CB$.

\begin{theorem}\label{thm:instar}
A position $(a,b,c)$ of $\Gamma(H)$ is a $\cP$-position if and only if $b=f(a,c)$, where
$$f(a,c)=\begin{cases}
0,& a=c;\\
a+c-2,& a\ne c \text{ both odd};\\
a+c-1,& \{a,c\}=\{2k,2k+1\}\text{ for some }k\ge1;\\
a+c,& \text{otherwise.}
\end{cases}$$
\end{theorem}
\begin{proof}
Put $d(a,c)=a+c-f(a,c)$, so $d(a,a)=2a$ and $d(a,c)\in\{0,1,2\}$ for $a\ne c$. Let $S=\{(a,f(a,c),c)\}$. Write a position as $(a,a+c-e,c)$. A move from $A$ removes $t\ge1$ stones and adds $0\le j<t$ stones to $B$; it lands in $S$ iff $j=e-\delta'-t$ with $\delta'=d(a-t,c)$, that is, iff
$$\frac{e-\delta'}{2}<t\le e-\delta'. \eqno(\ast)$$
The same holds for moves from $C$ with $s$ in place of $t$ and $\delta''=d(a,c-s)$. We verify Lemma~\ref{lem:kernel}.

\smallskip\noindent\emph{(a) No move from $S$ to $S$.} A move from $B$ changes only $b$. For moves from $A$ or $C$ let $e=d(a,c)$. If $a=c$ the position is a $\cP$-position by Lemma~\ref{lem:zero}, hence has no option in $S$ once (b) is known for smaller positions; directly, $(\ast)$ with $e=2a$ and $\delta'\le2$ forces $t=a$, where $\delta'=d(0,a)=0$ and $(\ast)$ fails. If $e=0$, $(\ast)$ is impossible. If $e=1$, $(\ast)$ forces $t=1$ and $\delta'=0$; but lowering the even element of $\{2k,2k+1\}$ by one gives two distinct odd numbers (defect $2$) and lowering the odd one gives two equal numbers (defect $4k$). If $e=2$, then $a\ne c$ are odd and $(\ast)$ allows only $(t,\delta')=(2,0)$ or $(1,1)$. Lowering one heap by $2$ leaves two odd numbers, of defect at least $2$. Lowering one by $1$ gives an even number and an odd number; the defect is $1$ only if they are $2k$ and $2k+1$ with the odd one unchanged, which would give $a=c$.

\smallskip\noindent\emph{(b) Positions outside $S$.} If $b>f(a,c)$, a pure removal from $B$ reaches $S$. Let $b<f(a,c)$, i.e.\ $e>\delta:=d(a,c)$. Then $a\ne c$; by symmetry let $a<c$, and by Lemma~\ref{lem:zero} let $a\ge1$.

If $e>2a$ then $c>a+b$ and the position is an $\cN$-position by Theorem~\ref{thm:polygon}. If $a\le e<2a$ then $b\le c<a+b$, and if $e=2a\ge c$ then $b\le a<b+c$; in both cases Lemma~\ref{lem:dump} applies.

Let $e=2a<c$. We use a move from $C$ with the following $s$, for which $(\ast)$ holds:
\begin{itemize}
\item $a=1$: then $c$ is even (as $\delta<2$) and $c\ge4$; take $s=2$, $\delta''=d(1,c-2)=0$.
\item $a$ even, $c\ne 3a-1$: $s=2a-1$; the pair $(a,c-2a+1)$ has distinct entries, not both odd, so $\delta''\in\{0,1\}$.
\item $a$ even, $c=3a-1$: $s=2a$; $\delta''=d(a,a-1)=0$.
\item $a\ge3$ odd, $c$ odd: $s=2a-1$; $c-2a+1$ is even, so $\delta''\in\{0,1\}$.
\item $a\ge3$ odd, $c$ even, $c\ne3a-1$: $s=2a$; $c-2a$ is even, at least $2$, and $\ne a-1$, so $\delta''=0$.
\item $a\ge3$ odd, $c=3a-1$: $s=2a-2$; $\delta''=d(a,a+1)=0$, and $(\ast)$ holds since $a>2$.
\end{itemize}

Let $\delta<e<a$.
\begin{itemize}
\item If $c$ is even or $a-e$ is even, take $t=e$. The pair $(a-e,c)$ has distinct entries, not both odd, and is not of the form $\{2k,2k+1\}$ because $a-e+1\le a<c$. So $\delta'=0$ and $(\ast)$ holds.
\item If $c$ and $a-e$ are odd and $e$ is even, then $a$ is odd, $\delta=2$ and $e\ge4$. Take $t=e-2$: the pair $(a-e+2,c)$ consists of distinct odd numbers, $\delta'=2$, and $(\ast)$ holds.
\item If $c$ and $a-e$ are odd and $e\ge3$ is odd, take $t=e-1$: $a-e+1$ is even and $c$ is odd, so $\delta'\in\{0,1\}$ and $(\ast)$ holds in both cases.
\item If $c$ and $a-e$ are odd and $e=1$, then $\delta=0$, $a$ is even and $c\ne a+1$. Move from $C$ with $s=1$: $a$ and $c-1$ are distinct even numbers, $\delta''=0$, and $(\ast)$ holds.
\end{itemize}
\end{proof}

\section{The digraph $A\to B\rightleftarrows C$}

Let $H$ have edges $AB$, $BC$, $CB$. For $a\ge1$ let $K=K(a)$ be the least power of two exceeding $a$, and call $a$ \emph{Mersenne} if $a=K-1$.

\begin{theorem}\label{thm:last}
The $\cP$-positions of $\Gamma(H)$ are the positions with an empty heap and two equal heaps, together with the following positive positions $(a,b,c)$:
\begin{itemize}
\item[(1)] $a=b+c$, where $b\ge2c$ if $c$ is a power of two and $b\ge2c-1$ otherwise;
\item[(2)] $a<c<K$ and $b=a+c-1$;
\item[(3)] $c\ge K$, $a$ not Mersenne, and $b=a+c$, except that $b=a+c-2$ when $a$ and $c$ are both odd;
\item[(4)] $a$ Mersenne, $c\ge K$, and: $b=a+c$ if $c\equiv0$; $b=a+c-2$ if $c\equiv1$; $b=c-a$ if $c\equiv-1$ and $c\ge2K-1$ $($all congruences modulo $K)$.
\end{itemize}
\end{theorem}

For $a=1$ the last two clauses of (4) coincide. The rest of this section proves the theorem.

\begin{lemma}\label{lem:lastcand}
Every positive $\cP$-position is of one of the types
$$\text{I}:\ a<c<b\le a+c;\qquad \text{II}:\ c=a+b,\ b>a;\qquad \text{III}:\ a=b+c,\ b>c.$$
\end{lemma}
\begin{proof}
Lemma~\ref{lem:dump} for $AB$, $BC$, $CB$ excludes $b\le c<a+b$, $c\le a<b+c$ and $b\le a<b+c$. If $a<b+c$ this gives $c>a$, $b>a$, and $b>c$ or $c=a+b$ (using Theorem~\ref{thm:polygon}). If $a=b+c$ it gives $b>c$.
\end{proof}

Fix $a\ge1$ (the \emph{row}). For $c>a$ and $1\le e\le a$ let $\pt{c}{e}$ denote the type I position $(a,c+e,c)$, and for $c>2a$ let $\pt{c}{-a}$ denote the type II position $(a,c-a,c)$. We write $\pt{c}{e}_a$ when the row must be specified, and call $\pt{c}{a}$ the \emph{top} of row $a$ at column $c$.

\begin{lemma}\label{lem:lasttargets}
Let $S$ be any set of positions each of which has an empty heap or is of type I, II or III.
\begin{itemize}
\item[(i)] The options in $S$ of a type III position $(b+c,b,c)$ that matter are the type I positions $(a',b',c)\in S$ with $b'\ge b$; more precisely, its options obtained by removing from $A$ that lie in $S$ are exactly these.
\item[(ii)] The options of $\pt{c}{e}_a$ of type I or II are exactly:
\begin{itemize}
\item[(B)] $\pt{c'}{e'}_a$ with $e'<e$ and $0\le c'-c<(e-e')/2$;
\item[(C)] $\pt{c'}{e'}_a$ with $e'>e$ and $(e'-e)/2<c-c'\le e'-e$;
\item[(A)] if $e\ge1$: $\pt{c}{e''}_{a'}$ with $a'<a$, $e\le e''\le a'$ and $e''-e<a-a'$.
\end{itemize}
No option of $\pt{c}{e}_a$ reached by a move from $A$, or from $B$ or $C$ when $e\ge 1$, or from $C$ when $e=-a$, is of type III or has an empty heap and two equal heaps.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Moves from $A$ reach $(a',b',c)$ with $b'\ge b$, $a'+b'<2b+c$. As in the proof of Theorem~\ref{thm:path}, such a position is not of type II or III and has no empty heap with equal others, and every type I position $(a',b',c)$ with $b'\ge b$ is reached because $a'<c<b$.

(ii) Let $x=(a,b,c)$ with $b=c+e$. A move from $B$ removes $i$ stones and adds $j<i$ to $C$: the result $(a,b-i,c+j)$ has $e'=e-i-j$ and $c'-c=j$, and $j<i$ is equivalent to $c'-c<(e-e')/2$. A move from $C$ gives $(a,b+j,c-i)$ with $e'=e+i+j$, $c-c'=i$, and $0\le j<i$ is equivalent to $(e'-e)/2<c-c'\le e'-e$. A move from $A$ gives $(a-i,b+j,c)$, so $e''=e+j$ with $j<i=a-a'$; it is of type I iff $e''\le a'$ and never of type II, since $b+j>c$. For $e=-a$ the position is degenerate at $C$ and by Corollary~\ref{cor:deg} only moves from $C$ matter. The remaining exclusions are immediate: after a move from $B$ or $C$ from a type I position, $c'>a$ or $b'>a$ rules out type III, and an empty heap would require $c'=a$ or $b'=a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:last}]
Let $S$ be the set described. By Lemmas~\ref{lem:zero}, \ref{lem:lastcand} and~\ref{lem:kernel} it suffices to show, for every position $x$ of type I, II or III, that $x\in S$ iff $x$ has no option in $S$; by Lemma~\ref{lem:lasttargets} and Corollary~\ref{cor:deg} only the listed options need to be considered. In row $a$ the points of $S$ are: $\pt{c}{a-1}$ for $a<c<K$; for $c\ge K$ and $a$ not Mersenne, $\pt{c}{a}$, or $\pt{c}{a-2}$ if $a,c$ are odd; for $a$ Mersenne, $\pt{c}{a}$ if $c\equiv0$, $\pt{c}{a-2}$ if $c\equiv 1$ and $a\ge3$, and $\pt{c}{-a}$ if $c\equiv-1$, $c\ge 2K-1$.

\smallskip\noindent\textbf{Step 1: type III.} A type I point $(a',b',c)$ of $S$ has $b'\le a'+c\le 2c-1$, with equality iff $a'=c-1$ and the point is a top. If $c\ge2$ is a power of two, row $c-1$ is Mersenne with $K(c-1)=c$ and its top at column $c$ lies in $S$, so the maximum of $b'$ is $2c-1$. If $c\ge3$ is not a power of two, then $K(c-1)>c$, so in row $c-1$ the point of $S$ at column $c$ has $b'=2c-2$, and lower rows give $b'\le 2c-2$. If $c=1$ there is no such point. By Lemma~\ref{lem:lasttargets}(i), $(b+c,b,c)$ has no option in $S$ iff $b$ exceeds this maximum, which is condition (1).

\smallskip\noindent\textbf{Step 2: even rows kill.} If $a'$ is even and $c\ge K(a')$, the top $\pt{c}{a'}_{a'}$ lies in $S$. By (A), $\pt{c}{e}_a$ with $a=a'+k$ has it as an option iff $a'-k+1\le e\le a'$. Taking all even $a'$ with $2\le a'<a$ and $c\ge K(a)$ we obtain: if $a$ is even, every $\pt{c}{e}_a$ with $1\le e\le a-2$ has an option in $S$; if $a$ is odd, every $\pt{c}{e}_a$ with $e=a-1$ or $1\le e\le a-3$ has an option in $S$. (For consecutive admissible $k$ the intervals $[a-2k+1,a-k]$ overlap or abut, and for the largest $k$ the interval contains $1$.)

\smallskip\noindent\textbf{Step 3: $a$ even, $c\ge K$.} Here $S$ contains only the top.
\emph{Top:} it has no (A)- or (C)-options, and its (B)-options are points of row $a$ with smaller $e$ at columns $\ge c$, none of which is in $S$.
\emph{$e=a-1$:} for $c>K$, (C) gives the option $\pt{c-1}{a}\in S$. For $c=K$, (A) gives the top of row $a-1$ at column $K$; if $a>K/2$ this row is odd, not Mersenne, with $K(a-1)=K$ and $K$ even, and if $a=K/2$ it is Mersenne with $K(a-1)=K/2$ dividing $K$; in both cases the top lies in $S$.
\emph{$e\le a-2$:} Step 2.
\emph{$e=-a$:} if $c-a-1\ge K$, (C) gives $\pt{c-a-1}{a}\in S$. Otherwise let $c'=c-a$ if $c-a<K$ and $c'=K-1$ if $c-a=K$; then $a<c'<K$, and (C) gives $\pt{c'}{a-1}\in S$.

\smallskip\noindent\textbf{Step 4: $a$ odd, not Mersenne, $c\ge K$.} Then $a\ge5$, $K\ge8$, and by Step 2 it remains to treat $e\in\{a,a-2,-a\}$.
\emph{$c$ even, top:} it lies in $S$; its only (B)-option that could lie in $S$ is $\pt{c}{a-2}$, which does not for even $c$.
\emph{$c$ even, $e=a-2$:} if $c>K$, (C) gives $\pt{c-2}{a}\in S$. If $c=K$, (A) gives the top of row $a-2$ at column $K$, which lies in $S$ (row $a-2$ is odd and either non-Mersenne with the same $K$, or equal to $K/2-1$).
\emph{$c$ odd, $e=a-2$:} it lies in $S$. Its (A)-options are $\pt{c}{a-2}_{a-1}$, not in $S$ because row $a-1$ is even and $c\ge K(a-1)$, and the top of row $a-2$ at the odd column $c$, not in $S$. Its (C)-options are $\pt{c-1}{a-1}$ and $\pt{c-2}{a}$, not in $S$. It has no (B)-option in $S$.
\emph{$c$ odd, top:} (B) gives $\pt{c}{a-2}\in S$.
\emph{$e=-a$:} if $c-a>K$ and $c-a$ is odd, (C) gives the top $\pt{c-a-1}{a}\in S$; if $c-a>K$ and $c-a$ is even, (C) gives $\pt{c-a-1}{a-2}\in S$. If $c-a\le K$, (C) gives $\pt{c'}{a-1}\in S$ with $c'=c-a$ or $c'=K-1$ as in Step 3.

\smallskip\noindent\textbf{Step 5: $a<c<K$.} Here $a\ge2$ is not Mersenne and $S$ contains $\pt{c}{a-1}$.
\emph{$e=a-1$:} its only (A)-option is the top of row $a-1$ at column $c$, which is not in $S$ (if $a-1\ge K/2$ the point of $S$ there is $\pt{c}{a-2}$; if $a-1=K/2-1$ tops occur only at multiples of $K/2$). Its only (C)-option is $\pt{c-1}{a}$, not in $S$. It has no (B)-option in $S$.
\emph{Top:} (B) gives $\pt{c}{a-1}\in S$.
\emph{$e\le a-2$:} for $K/2\le a'<a$ the point $\pt{c}{a'-1}_{a'}$ lies in $S$, and by (A) it is an option iff $a-2k\le e\le a-k-1$ with $k=a-a'$; these $e$ fill $[K-a,a-2]$. For even $a'$ with $2\le a'\le K/2-2$ the top $\pt{c}{a'}_{a'}$ lies in $S$ and is an option iff $2a'-a+1\le e\le a'$; these $e$ fill $[1,K/2-2]$. Since $K-a\le K/2$, together they cover $[1,a-2]$.

\smallskip\noindent\textbf{Step 6: $a$ Mersenne, $a\ge3$.} Now $K=a+1$ and every column $c>a$ satisfies $c\ge K$. By Step 2 the points with $e=a-1$ or $e\le a-3$ have options in $S$ and are not in $S$. For even $c$, $\pt{c}{a-2}$ has the (A)-option given by the top of row $a-2$, which lies in $S$. Write $T(c)=\pt{c}{a}$, $Z(c)=\pt{c}{a-2}$ for odd $c$, and $W(c)=\pt{c}{-a}$. By Lemma~\ref{lem:lasttargets}, their options among points of $S$ are contained in:
$$T(c)\to Z(c),\ W(c')\ (c\le c'\le c+a-1);\qquad Z(c)\to T(c-2),\ W(c')\ (c\le c'\le c+a-2);$$
$$W(c)\to Z(c')\ (c-2a+2\le c'\le c-a),\ T(c')\ (c-2a\le c'\le c-a-1).$$
(The (A)-options of $Z(c)$ for odd $c$ are $\pt{c}{a-2}_{a-1}$ and the top of row $a-2$ at an odd column, neither in $S$.) Consider residues modulo $K$.
$T(c)$, $c\equiv0$: $Z(c)$ has $c$ even, and the $W$-range covers residues $0,\dots,K-2$; no option in $S$.
$T(c)$, $c\equiv1$: the option $Z(c)$ is in $S$. $T(c)$, $c\equiv r$ with $2\le r\le K-1$: the option $W(c+K-1-r)$ is in $S$.
$Z(c)$, $c\equiv1$: $T(c-2)$ has residue $K-1\ne0$, and the $W$-range covers residues $1,\dots,K-2$; no option in $S$.
$Z(c)$, $c\equiv r$ odd, $r\ge3$: the option $W(c+K-1-r)$ is in $S$.
$W(c)$, $c\equiv-1$: the $Z$-range covers residues $3,\dots,K-1,0$ and the $T$-range covers $1,\dots,K-1$; no option in $S$.
$W(c)$, $c\not\equiv-1$: the $T$-range consists of $K-1$ consecutive columns omitting only the residue of $c+1\not\equiv0$, so it contains a multiple of $K$, which is at least $K$; that top is in $S$.

\smallskip\noindent\textbf{Step 7: $a=1$.} The only options to consider are $\pt{c}{1}\to\pt{c}{-1}$ and $\pt{c}{-1}\to\pt{c-2}{1}$. Hence $\pt{c}{1}$ has no option in $S$ iff $c$ is even, and $\pt{c}{-1}$ has none iff $c$ is odd.
\end{proof}

\section{Summary: three live vertices}

\begin{theorem}\label{thm:main}
Let $G$ be a digraph with exactly three live vertices whose live part is weakly connected. Then the live part is isomorphic to one of R1--R10, N1, N2, N3, and the $\cP$-positions of $\mathrm{DTN}(G)$ are given explicitly by Theorems~\ref{thm:rigid}, \ref{thm:path}, \ref{thm:instar} and~\ref{thm:last} applied to the live heaps.
\end{theorem}
\begin{proof}
Combine Lemma~\ref{lem:live} with the enumeration in Section~\ref{sec:rigid} and the four theorems.
\end{proof}

\begin{corollary}[Isolation of the golden ratio]\label{cor:phi}
Among the $13$ games of Theorem~\ref{thm:main}, the description of the $\cP$-positions involves an irrational number only for the directed $3$-cycle R1. In the other twelve the conditions are linear equalities and inequalities with rational coefficients, combined with parity, divisibility, floor-parity, power-of-two, or $3$-adic conditions. In particular:
\begin{itemize}
\item adding one reversed edge to the $3$-cycle gives R8, where the threshold $\phi$ is replaced by $2$; adding two gives R9 (threshold $1$); adding three gives R10 (no positive $\cP$-position);
\item deleting an edge of the $3$-cycle gives N1, where by Corollary~\ref{cor:pathF} the threshold is $b/a=1/2$, with exceptions on the line $a=2b-1$ governed by parity and the $3$-adic valuation.
\end{itemize}
\end{corollary}

\section{Further remarks and open problems}

\begin{proposition}\label{prop:K4}
Let $H$ be the complete digraph on four vertices (all twelve edges). A position of $\Gamma(H)$ is a $\cP$-position if and only if every value occurs an even number of times among its four heaps.
\end{proposition}
\begin{proof}
Let $S$ be the set of such positions. From a position in $S$, a pure removal changes one heap from $p$ to $p-i$ and makes the multiplicity of $p$ odd. A transfer changes heaps $p\to p-i$ and $q\to q+j$ with $1\le j<i$; for all multiplicities to stay even we would need $\{p,p-i\}=\{q,q+j\}$, which forces $i=j$ or $-i=j$. So no move leads from $S$ to $S$. From a position outside $S$, the set $O$ of values of odd multiplicity has $2$ or $4$ elements. If $O=\{o_1<o_2\}$, lower a heap of size $o_2$ to $o_1$. If $O=\{o_1<o_2<o_3<o_4\}$, remove $o_4-o_1$ stones from the heap of size $o_4$ and add $o_3-o_2<o_4-o_1$ stones to the heap of size $o_2$. In both cases the result is in $S$. Apply Lemma~\ref{lem:kernel}.
\end{proof}

\begin{remark}
The argument of Proposition~\ref{prop:K4} fails for complete digraphs on six or more vertices, since $|O|$ can then exceed $4$.
\end{remark}

We close with open problems.
\begin{enumerate}
\item \textbf{Four or more live vertices.} Theorem~\ref{thm:polygon}, Corollary~\ref{cor:deg} and Theorem~\ref{thm:SG} hold for all digraphs. Is there an analogue of rigidity that predicts when all $\cP$-positions are degenerate? The directed $4$-cycle has the non-degenerate $\cP$-position $(1,1,1,1)$.
\item \textbf{Sources of out-degree one.} For three vertices the non-rigid digraphs are exactly those with a source of out-degree $1$. Does this have a counterpart for larger digraphs?
\item \textbf{A second irrational.} Find a digraph, or a natural variant of the rule $0\le j<i$, whose $\cP$-positions involve an irrational number other than through the $3$-cycle. Remark~\ref{rem:euclid} suggests looking for symmetries that close up a Euclidean-type recursion.
\item \textbf{Disconnected live parts.} For three live vertices these require the Sprague--Grundy values of the two-vertex games, which we have not determined.
\item \textbf{Sprague--Grundy values of Triangle Game.} Theorem~\ref{thm:SG} gives $\max-(\text{sum of the others})\le g\le$ total. A closed form remains open, as asked in \cite{AIIKSWY}.
\end{enumerate}

\end{document}